\documentclass{amsart}
\usepackage[a4paper,top=2cm,bottom=2cm,left=3cm,right=3cm,centering,heightrounded,marginparwidth=3.5cm,marginparsep=.2cm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathbb A}
\newcommand{\Oalg}{\mathcal O_{\overline{\Q}}}
\newcommand{\Pp}{\mathcal P^{(p)}}
\newcommand{\Ap}{\A_f^{(p)}}
\newcommand{\Bp}{{\widehat{\Z}^{(p)}}}
\newcommand{\Gp}{\Q_{>0}^{\times}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Spec}{\operatorname{Spec}}

\title[The topology of arithmetic orbit packets]{The topology of positive-characteristic packets in Deninger's dynamical systems}
\author{Lucas Duchet-Annez}
\thanks{ORCID: \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}}
\hypersetup{pdftitle={The topology of positive-characteristic packets in Deninger's dynamical systems},pdfauthor={Lucas Duchet-Annez}}
\begin{document}
\begin{abstract}
Fix a prime of an algebraic extension of the rational numbers. We
determine the topology that the full packet of residue characters at
this prime inherits from the unrestricted character suspension. An open
set is a union of conditions requiring nontriviality on finitely many
primary components. The Kolmogorov quotient is therefore a product of
Sierpi\'{n}ski spaces. The description includes characters of infinite
kernel and recovers the known indiscreteness of the finite-kernel locus.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

Fix a prime and allow the residue character to vary without any
restriction on its kernel. Which characters can be distinguished by
open sets in the ambient suspension? Theorem~\ref{thm:intro} answers
this question for the entire packet, including its specialization
order and a basis for its topology.

Deninger constructs arithmetic dynamical systems by suspending a space of
multiplicative characters under rational powering \cite{D}. At a point
with finite residue field, the periodic orbits occur in a packet
parametrized by a compact mapping torus. There are two topologies to
distinguish: the topology of this mapping torus and the topology induced
by the character suspension. Deninger's Theorem~7.10 gives continuous
bijections, and the remarks following it caution that they need not be
homeomorphisms; see also \cite[Theorem~4.4]{DS}. In the unrestricted
construction of Morishita \cite[Remark~2.1.13 and Section~2.2]{M},
Theorems~2.2.8 and~2.2.9 describe the corresponding maps as
homeomorphisms. We study the topology induced by the ambient quotient
in \cite[(2.2.1)]{M}.

Le Blanc \cite[Theorem~9.6]{LB} proves that the periodic packet in
the full rational suspension is indiscrete, including the finite-kernel
case. Alderliefste \cite[Sections~3--4]{Ald} identifies the image of
Morishita's parametrization with the finite-kernel characters and
studies the inherited topology over a fixed admissible orbit for
abelian extensions. In that setting the prime may vary and the
Kolmogorov quotient records the prime. Here we hold the prime fixed
and allow arbitrary primary components to vanish. We give a direct
proof that the resulting support topology is exactly the one induced
by the Galois quotient, localization and suspension.

All comparisons with \cite{M} concern version~5 and the unrestricted
character group in its equation~(2.2.6).

Let \(K\subseteq\overline{\Q}\) be an algebraic extension of \(\Q\), and let
\(\mathfrak p\) be a prime of \(\mathcal O_K\) over the rational prime \(p\).
For a character at a geometric prime over \(\mathfrak p\), its
\emph{support} is the set of primes \(\ell\ne p\) for which it is
nontrivial on the \(\ell\)-primary roots of unity of the geometric residue
field. Rational powering and the decomposition group preserve this
support, so it is defined on the packet as well.

\begin{theorem}\label{thm:intro}
Let \(\Gamma_{\mathfrak p}\) be the unrestricted packet and write \(\Pp\)
for the set of rational primes other than \(p\).
The support map
\[
  \supp\colon\Gamma_{\mathfrak p}\longrightarrow 2^{\Pp}
\]
is surjective. Give \(2^{\Pp}\) the topology with basis
\(\{T:S\subseteq T\}\), for finite \(S\subseteq\Pp\).
The open sets of \(\Gamma_{\mathfrak p}\) are exactly the inverse images
of open sets in \(2^{\Pp}\). In particular,
\[
  y\in\overline{\{x\}}\quad\Longleftrightarrow\quad
  \supp(y)\subseteq\supp(x),
\]
where closure is taken in the packet. The finite-kernel packet in the
corresponding restricted space is indiscrete.
\end{theorem}

With supports replaced by their complements this is the power-cofinite
topology of Laca--Raeburn \cite[Proposition~2.4]{LR}. On the adeles
they compute orbit closures, classify noninvertible quasi-orbits by
zero sets and describe the quotient topology
\cite[Lemma~3.2, Proposition~3.3 and Theorem~3.7]{LR}.
Setting the missing \(p\)-component to zero and taking inverse
suspension time as the real component puts the model below in their
noninvertible locus. On zero sets containing \(p\) and omitting the
real place, the power-cofinite basic opens exclude finitely many
other primes. These are precisely the support tests in the theorem.
The proof gives both directions of the comparison with the ambient
subspace topology, as well as an explicit approximation at the character
stage. For related opens on a different arithmetic quotient, see
Connes--Consani \cite[Remark~3.8]{CC}.

\section{Characters over a geometric prime}

Let \(G_K=\Gal(\overline{\Q}/K)\). We use the pointwise topology on the set
of pairs \((\mathfrak P,\chi)\), where \(\mathfrak P\) is a point of
\(\Spec\Oalg\) and \(\chi\colon\kappa(\mathfrak P)^\times\to\C^\times\)
is a group homomorphism. It is the topology of evaluation on
\(\Oalg\), viewing the pair as the multiplicative map extending
\(\chi\) by zero on \(\mathfrak P\). Take the Galois quotient, and then
the colimit over the positive integers ordered by divisibility, with
transition from stage \(n\) to stage \(mn\) given by
\(\chi\mapsto\chi^m\). The colimit has the final topology. Denote the
resulting space by \(\check X_K(\C)\). The powering action extends
to \(\Gp\). Write
\[
  X_K^{\mathrm{dyn}}=
  \big(\check X_K(\C)\times\R_{>0}\big)/\Gp,
  \qquad q\cdot(\chi,t)=(F_q\chi,t/q)
\]
with its quotient topology; \(F_m\chi=\chi^m\) for positive integers
\(m\). The packet \(\Gamma_{\mathfrak p}\) is the subset represented
by pairs over \(\mathfrak p\). Its topology throughout is the subspace
topology unless otherwise specified. These are the character
presentation and quotient topologies of \cite[Sections~2.1--2.2]{M}; we
treat the finite-kernel variant separately below.

Fix a geometric prime \(\mathfrak P\) above \(\mathfrak p\).
Its residue field is an algebraic closure of \(\F_p\): it is
algebraic over \(\F_p\), and a monic polynomial over it can be lifted
to a monic polynomial over \(\Oalg\) and split there. The image
of the decomposition group on the residue field is the profinite
group \(\Gal(\kappa(\mathfrak P)/\kappa(\mathfrak p))\); we view its
image on residue units as a closed subgroup \(D\) of
\(\prod_{\ell\ne p}\Z_\ell^\times\), where
\[
   \Bp=\prod_{\ell\ne p}\Z_\ell,\qquad
   \Ap=\prod_{\ell\ne p}'(\Q_\ell,\Z_\ell).
\]
Here and below the restricted product is with respect to the indicated
compact open subrings. The Galois orbits above \(\mathfrak p\) can
be represented over this one prime; two such representatives differ
by the decomposition group. These are the fibre descriptions in
\cite[(2.2.4)--(2.2.6)]{M}.

Choose an isomorphism \(\iota\colon\kappa(\mathfrak P)^\times
\xrightarrow{\sim}\mu_{(p')}(\C)\), where the target is the group
of roots of unity of order prime to \(p\). Identifying characters by
\(\chi_a(z)=\iota(z^a)\) identifies their group with \(\Bp\),
with powering given by multiplication. This identification is a
homeomorphism at the fixed geometric prime: a finite list of
evaluations on residue units amounts to tests on a finite cyclic
subgroup, and conversely every residue unit has a lift to \(\Oalg\).
The Galois action on these characters is by multiplication by units
in \(D\). The choice between the action and its inverse does not change
this quotient.

Multiplication by every positive integer is injective on \(\Bp\).
The localized character set is \(\Ap\), since stage \(n\) maps to
\(n^{-1}\Bp\) by \(a\mapsto a/n\), and these subsets exhaust the
restricted product. The quotient by \(D\) commutes with the localization.
Indeed, one may compare any two rationalized representatives at a
common integral stage, where the equivalence is exactly multiplication
by an element of \(D\). Thus there is a bijection of underlying sets
\begin{equation}\label{eq:model}
  \big(\Ap\times\R_{>0}\big)/(D\times\Gp)
       \xrightarrow{\sim}\Gamma_{\mathfrak p},
  \qquad (d,q)\cdot(a,t)=(dqa,t/q).
\end{equation}
We do not infer a homeomorphism by taking a fibre of a quotient.
Instead, we compare topologies directly.

\section{The subspace topology}

\begin{lemma}\label{lem:approx}
Suppose \(a,b\in\Bp\) and \(\supp(b)\subseteq\supp(a)\).
For every \(s,t>0\), there are \(q_j\in\Gp\) with
\[
  q_j a\in\Bp,\qquad q_j a\longrightarrow b\text{ in }\Bp,
  \qquad q_j\longrightarrow s/t\text{ in }\R .
\]
\end{lemma}

\begin{proof}
It suffices to realize any finite collection of congruences modulo
\(\ell^{m_\ell}\) at primes \(\ell\ne p\), with \(q_j\) arbitrarily
close to \(s/t\). Take a positive integer \(d\) having valuation
\(v_\ell(a_\ell)\) at the finitely many tested primes with
\(a_\ell\ne0\), and no other prime factors. Then
\(a'=a/d\in\Bp\), and \(a'_\ell\) is a unit at the tested primes where
\(a_\ell\ne0\). At a tested prime where \(a_\ell=0\) the target is zero,
so there is no constraint. With \(q=u/(dp^k)\), the remaining
congruences are
\[
     u\equiv p^k b_\ell(a'_\ell)^{-1}\pmod{\ell^{m_\ell}} .
\]
By the Chinese remainder theorem they give one residue class modulo a
fixed integer \(M\) prime to \(p\). Choose \(u>0\) in that class
within \(M\) of \(dp^k s/t\), for \(k\) large enough.
Then \(qa=u p^{-k}a'\in\Bp\), and
\(\lvert q-s/t\rvert\le M/(dp^k)\). Taking an increasing exhaustive
sequence of finite congruence tests proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:intro}]
First, every point admits a stage-one representative with some time:
if it is written \((a/n,s)\) in \eqref{eq:model}, it is equivalent
to \((a,s/n)\). Suppose \(x=[a,s]\), \(y=[b,t]\) are such
representatives and \(\supp(b)\subseteq\supp(a)\).
By Lemma~\ref{lem:approx}, \((q_j a,s/q_j)\to(b,t)\) at the fixed
geometric prime and at stage one. All terms have image \(x\). The
stage-one map, followed by the suspension quotient, is continuous, so
the constant sequence at \(x\) converges to \(y\) in the subspace.

For the converse and the open-set description, for each \(\ell\ne p\)
consider the stage-one condition that the character, evaluated on every
element of \(\mu_{\ell^\infty}(\overline{\Q})\subset\Oalg^\times\),
is \(1\). This is closed by pointwise evaluation, is Galois invariant,
and is preserved and reflected by each powering map. For reflection,
a character of this divisible root-of-unity group whose \(m\)-th
power is trivial has image in the finite group \(\mu_m(\C)\).
A finite divisible group is trivial. Thus the condition descends
through the Galois quotient and the colimit to a closed
\(\Gp\)-invariant set. Its product with \(\R_{>0}\) descends to a closed
set in the suspension. On the packet it is exactly \(a_\ell=0\),
since reduction identifies the \(\ell\)-primary roots of unity in
\(\overline{\Q}\) with those in \(\kappa(\mathfrak P)\) for
\(\ell\ne p\). Consequently the inverse image of each basic
support-open set is open in the subspace, and a point whose support
is not contained in that of \(x\) cannot belong to \(\overline{\{x\}}\).

Finally, let \(V\) be open in the packet and let \([b,t]\in V\) be
represented at stage one. The inverse image under the fixed-prime
continuous map from \(\Bp\times\R_{>0}\) contains a neighbourhood
of \((b,t)\) specified by finitely many congruences
\(b_\ell\bmod \ell^{m_\ell}\) and an open interval about \(t\).
Let \(S\) be the tested primes where the specified residue is nonzero.
For every \(T\supseteq S\), choose \(c\in\Bp\) of support exactly \(T\)
satisfying those congruences. At a tested prime in \(T\) whose
specified residue is zero, one may take \(c_\ell=\ell^{m_\ell}\);
at an untested prime in \(T\), take \(c_\ell=1\).
Then \([c,t]\in V\). The first part of the proof shows that any
two points with support \(T\) are topologically indistinguishable,
so every point with such support is in \(V\). This yields an entire
basic support neighbourhood inside \(V\) and also shows that all
supports occur (or simply take a vector of zeroes and ones).

For the finite-kernel construction the same continuity argument
can be carried out in the restricted ambient space. All relevant
stage-one characters have finite kernel, and the approximants
in Lemma~\ref{lem:approx} have finite kernel whenever \(\chi_a\) does:
they are obtained by changing the valuations of \(a\) at only
finitely many primes. Any two points in the restricted packet have
full support. The constant sequence argument in both directions
proves indiscreteness in the restricted ambient topology as well.
\end{proof}

\begin{remark}\label{rem:quotient}
The same proof determines the quotient topology on the left of
\eqref{eq:model}. For that topology coordinate vanishing descends
directly from the adeles, and Lemma~\ref{lem:approx} and the congruence
neighbourhood argument give the reverse inclusion of topologies.
Thus \eqref{eq:model} is also a homeomorphism when the left is
given its adelic quotient topology. The argument for the ambient
subspace above is needed to identify the two topologies.
\end{remark}

\section{Mapping tori and coverings}

Let \(U=\prod_{\ell\ne p}\Z_\ell^\times\).

\begin{proposition}[Alderliefste {\cite[Lemma~3.1]{Ald}}]\label{prop:image}
The map \((u,n)\mapsto\chi_{nu}\) in \cite[(2.2.7)]{M} has image
precisely the finite-kernel characters. This is a proper subset of
the unrestricted character group, even after allowing Galois conjugacy.
\end{proposition}
\begin{proof}
On the \(\ell\)-primary summand the kernel has order
\(\ell^{v_\ell(a_\ell)}\) if \(a_\ell\ne0\), and is the whole
summand otherwise. The total kernel is finite exactly when all
coordinates are nonzero and only finitely many valuations are positive.
In that case take \(n=\prod_{\ell\ne p}\ell^{v_\ell(a_\ell)}\)
and \(u=a/n\). Conversely \(nu\) always satisfies these conditions.
Multiplication by \(D\) preserves the valuations, and the trivial
character has infinite kernel.
\end{proof}

This is the positive-characteristic case of Deninger's
finite-torsion-kernel condition \cite[Sections~4,~7]{D}. Absorbing \(n\) into time gives
a representative in \(U\). If two unit representatives are related
by \((d,q)\) in \eqref{eq:model}, then \(v_\ell(q)=0\) for every
\(\ell\ne p\), so \(q\in p^\Z\). The finite-kernel packet is therefore
the image of the continuous bijection
\begin{equation}\label{eq:torus}
  \big((U/D)\times\R_{>0}\big)/p^\Z
  \longrightarrow \Gamma_{\mathfrak p}^{\mathrm{fin}},
  \qquad p^r\cdot(u,t)=(p^r u,p^{-r}t).
\end{equation}
The source has its mapping-torus topology. It is compact Hausdorff:
in logarithmic time it is the quotient of
\((U/D)\times[0,\log p]\) by gluing the two ends by a homeomorphism.
Also, its continuous time map to \(\R_{>0}/p^\Z\) separates points
represented by \((u,s)\) and \((u,t)\) if \(s/t\notin p^\Z\).
By Theorem~\ref{thm:intro}, the target of \eqref{eq:torus} is instead
indiscrete. For finite residue field of cardinality \(p^f\), the
subgroup \(D\) is the closure of \(p^{f\Z}\) in \(U\); for
algebraically closed residue field it is trivial. This describes the
two cases of \cite[Theorems~2.2.8--2.2.9]{M} on the finite-kernel
locus without asserting a subspace homeomorphism.

Composing \eqref{eq:torus} with the inclusion into the unrestricted
packet still gives a proper image after localization.
For example the trivial character has empty support and cannot enter
the finite-kernel orbit even after localization. More subtly,
the vector \(a\) with \(a_\ell=\ell\) for every \(\ell\ne p\)
has full support but infinite kernel. A rational scalar changes the
valuations at only finitely many coordinates, so it cannot make
\(a\) into a unit vector. Full support characterizes the dense
topological class containing the finite-kernel locus, not that
locus as a set.

In particular, the orbit descriptions in \cite[Theorems~2.2.8--2.2.9]{M}
obtained from unit representatives apply set-theoretically to the
finite-kernel locus. Even there, any non-singleton orbit with its
induced topology is indiscrete, so an orbit parametrization by a
Hausdorff circle or line cannot be a subspace homeomorphism.

\begin{corollary}\label{cor:cover}
Every covering space of \(\Gamma_{\mathfrak p}\) is trivial, as is
every covering space of \(\Gamma_{\mathfrak p}^{\mathrm{fin}}\).
Every sheaf of abelian groups on either space has vanishing higher
sheaf cohomology.
\end{corollary}
\begin{proof}
The only open neighbourhood of a point with empty support in the
unrestricted packet is the whole packet. In the finite-kernel
packet the same holds at every point. A local trivialization of a
covering at one such point is therefore a global trivialization.
The global sections functor on sheaves of abelian groups is naturally
the stalk functor at that point, and hence is exact.
\end{proof}

In particular a monodromy computation on a circle in the mapping torus
is not a computation for a covering restricted to the same set of
points with the coarse topology. This conclusion about coverings
with the induced topology does not rule out recovering arithmetic
return maps in the finer model.


\begin{thebibliography}{LR}
\bibitem[A]{Ald}
F.~Alderliefste, \emph{Prime-fibre root restriction is a homeomorphism
precisely when there is one prime above \(p\)},
\href{https://hexagonmath.org/2612.00489v2}{Hexagon 2612.00489v2}.

\bibitem[CC]{CC}
A.~Connes and C.~Consani, \emph{Knots, primes and class field theory},
\href{https://arxiv.org/abs/2501.06560}{arXiv:2501.06560}.

\bibitem[D]{D}
C.~Deninger, \emph{Dynamical systems for arithmetic schemes},
Indag. Math. (N.S.) \textbf{37} (2026), no.~1, 25--136.
The numbering cited here is that of \href{https://arxiv.org/abs/1807.06400v4}{arXiv:1807.06400v4}.

\bibitem[DS]{DS}
C.~Deninger, \emph{Primes, knots and periodic orbits},
\href{https://arxiv.org/abs/2301.11643}{arXiv:2301.11643}.

\bibitem[LB]{LB}
A.-A.~Le Blanc, \emph{Absolute arithmetic geometry and the Frobenius flow},
\href{https://hexagonmath.org/2612.03822v1}{Hexagon 2612.03822v1}.

\bibitem[LR]{LR}
M.~Laca and I.~Raeburn, \emph{The ideal structure of the Hecke
\(C^*\)-algebra of Bost and Connes},
Math. Ann. \textbf{318} (2000), no.~3, 433--451;
\href{https://arxiv.org/abs/math/9911134}{arXiv:math/9911134}.

\bibitem[M]{M}
M.~Morishita, \emph{On a relation between Deninger's foliated dynamical
systems and Connes--Consani's adelic spaces},
\href{https://arxiv.org/abs/2508.15971v5}{arXiv:2508.15971v5}.
\end{thebibliography}
\end{document}